\documentclass[11pt]{article}
\usepackage{erdos107-paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\turn}[3]{[#1\,#2\,#3]}
\title{Nine pairwise alternating triangles force a convex heptagon}
\author{}
\date{\small AI-generated manuscript and Lean formalization}
\begin{document}
\maketitle

\begin{abstract}
Two triangles alternate if their six vertices form a convex hexagon and the
vertices of the two triangles alternate along its boundary. We determine
the smallest number of pairwise alternating triangles in general position
that forces seven vertices in convex position. Nine suffice, and an explicit
family of eight shows sharpness. The proof reduces the possible orientations
of triples to 128 linear orders, each with a convex heptagon. Both bounds
are formalized in Lean.
\end{abstract}

The Erd\H{o}s--Szekeres problem asks how many points in general position
force a convex polygon of a given size~\cite{ES}. Here we ask the
seven-vertex question under an extra hypothesis on the points.
Every pair of triangles already gives six vertices in convex position.
A seventh vertex need not extend that particular hexagon, so we allow
the heptagon to use vertices from any of the triangles.

All vertices are distinct points of the real plane, with no three collinear.
We call each triangle a \emph{color}. Two colors alternate when their six
vertices occur in the order \(A,B,A,B,A,B\) on the boundary of their convex
hull. A convex heptagon is a set of seven points in convex position.
Other points may lie inside it.

\begin{theorem}
The \(27\) vertices of any nine pairwise alternating triangles in general
position contain a convex heptagon. There exist eight pairwise alternating
triangles in general position whose \(24\) vertices contain no convex heptagon.
\end{theorem}

\section{Determinants and the cyclic order}

For points \(a,b,c\) let \(\turn{a}{b}{c}=\det(b-a,c-a)\).
For each point \(p\), the three products
\[
 \turn{p}{a}{b}\turn{p}{c}{d},\qquad
 -\turn{p}{a}{c}\turn{p}{b}{d},\qquad
 \turn{p}{a}{d}\turn{p}{b}{c}
\]
sum to zero. Also
\(\turn{a}{b}{c}-\turn{a}{b}{d}+\turn{a}{c}{d}-\turn{b}{c}{d}=0\).
Both identities follow by expanding the determinants.

On four points the sign of the product of the four increasing determinants
is independent of the order of the labels, since each adjacent swap flips
two factors. A negative product is equivalent to having one point inside
the triangle of the other three. Indeed a negative product gives either
one negative factor or one positive factor. Up to reversing all signs, the
four patterns for \((abc,abd,acd,bcd)\) and their interior points are
\[
 (-,+,+,+)\colon b,\quad (+,-,+,+)\colon a,\quad
 (+,+,-,+)\colon d,\quad (+,+,+,-)\colon c.
\]
For example, in the third case \(abc\) is counterclockwise and \(d\) is on
the positive side of \(ab\), \(bc\), and \(ca\). The three edge determinants
are its barycentric numerators, with sum \(\turn{a}{b}{c}\).
The other cases follow by relabeling. A point inside a triangle has the
three edge signs of that triangle, which gives the converse. By
Carath\'eodory's theorem~\cite{Car}, a point in the convex hull of the
other six lies in the triangle of three of them. Thus seven points are in
convex position exactly when every four-subset has a positive product.
We call this the even-parity test.

\begin{lemma}\label{lem:rounds}
A family of pairwise alternating triangles can be labeled in three rounds
of a single color order. In this labeling every increasing triple using
at most two colors has positive determinant. Any prescribed color can be
first.
\end{lemma}

\begin{proof}
Label the vertices of the prescribed color \(A\) as \(A_0,A_1,A_2\)
counterclockwise.
For each other color \(B\), choose its starting label so that \(A_r,B_r\)
alternate in that order for all \(r\) modulo three.

For two other colors \(B,C\), the alternating order is necessarily
\(B_0,C_j,B_1,C_{j+1},B_2,C_{j+2}\) for some \(j\) modulo three.
The case \(j=2\) is impossible. Number the vertices in the candidate
rounds \(A_r,B_r,C_r\) by \(0,\dots,8\) and write \(D_{ijk}\) for their
determinants. The counterclockwise orders for the three pairs are
\(013467\), \(023568\), and \(184275\).
Triples read from left to right in these words give
\[
 D_{013},D_{014},D_{023},D_{025},D_{034},D_{035},D_{125},D_{145}>0,
 \qquad D_{124},D_{245}<0 .
\]
With \(x=D_{012}\), \(y=D_{024}\), and \(z=D_{015}\), four instances of
the five-point identity give
\[
\begin{aligned}
 xD_{034}-D_{013}y+D_{014}D_{023}&=0,\\
 xD_{035}-D_{013}D_{025}+zD_{023}&=0,\\
 -xD_{145}+D_{014}D_{125}-zD_{124}&=0,\\
 xD_{245}-yD_{125}+D_{025}D_{124}&=0 .
\end{aligned}
\]
If \(x\geq0\), the first and fourth equations force \(y>0\) and \(y<0\).
If \(x<0\), the second and third force \(z>0\) and \(z<0\).

The two remaining phases mean \(B\) precedes \(C\) within every round,
or \(C\) precedes \(B\) within every round. These alternatives are
exclusive by the sign of \(\turn{B_0}{C_0}{B_1}\).
If three of the other colors formed a directed cycle, rename those
three \(A,B,C\) and label their vertices in candidate rounds \(A_r,B_r,C_r\). The three pair words would be
\(013467\), \(124578\), and \(205386\). They give
\[
 D_{014},D_{016},D_{034},D_{036},D_{046},D_{124},D_{136},D_{146},D_{236}>0,
 \qquad D_{023},D_{026}<0 .
\]
Writing \(x=D_{012}\), \(y=D_{024}\), and \(z=D_{126}\), we have
\[
\begin{aligned}
 D_{023}D_{046}-yD_{036}+D_{026}D_{034}&=0,\\
 -xD_{146}+D_{014}z-D_{016}D_{124}&=0,\\
 D_{016}D_{236}-D_{026}D_{136}+D_{036}z&=0 .
\end{aligned}
\]
The first and third identities force \(y,z<0\). The second forces \(x<0\).
This contradicts \(x-D_{014}+y-D_{124}=0\). A complete asymmetric
precedence relation with no directed triangle is transitive. Order the
other colors by precedence and put the reference color first. With this
labeling any triple using at most two colors occurs in the indicated
counterclockwise order of one of the pairs.
\end{proof}

\section{Three-color sign tables}

Assume for contradiction that a family of nine colors contains no convex
heptagon. Restrict to three colors and
number the nine points as in the preceding lemma. Only the 27 triples
with one vertex of each color, called \emph{rainbow triples}, have unknown sign. The following enumeration
uses the zero-sum determinant identities and the even-parity test.

\begin{enumerate}
\item Order the rainbow triples lexicographically and identify each
  with a Boolean flag that records a negative sign.
\item For each four-subset, use the four signed terms of its affine
  identity. For each five-subset and each pivot, use the three signed
  products of the five-point identity. Express the sign of each term
  by the parity of the permutation of its labels, the minus sign in
  the formula, and any rainbow flags involved.
\item Starting with the empty list of flags, append each of the two
  possible signs at each step. Reject an extension if a rule whose
  final flag has just been assigned has all its terms of the same sign.
  Rules with no flags can be omitted since the all-positive table
  is realized by points in increasing order on a parabola.
  In general position all factors are nonzero, so no geometric
  assignment is rejected.
\item There are 76 full lists remaining. For each list, discard it
  if one of the 36 seven-subsets passes the even-parity test.
\end{enumerate}

The three remaining lists are indexed by a \emph{designated color}.
Their negative triples consist exactly of the predecessor, vertex, and
successor of each occurrence of that color in the circular nine-word.
For each middle color the following table lists, for its three vertices
in order of their labels, counterclockwise triangles of other colors
that contain them.
\[
\begin{array}{c|ccc}
 \text{designated color} & \multicolumn{3}{c}{\text{containing triangles}}\\\hline
 0 & (1,2,8)&(1,2,4)&(1,5,7)\\
 1 & (0,2,3)&(0,3,5)&(0,6,8)\\
 2 & (0,1,3)&(0,4,6)&(0,1,7)
\end{array}
\]
Each membership follows by checking the three positive edge signs
from the same flags and using the barycentric numerators.

\section{Four colors and the global order}

On four colors numbered \(0,1,2,3\) in their cyclic order, there are
\(3^4=81\) tables of designations, because each of the four color
triples has three possibilities. Such a table specifies every sign.
Retain a table if every seven-subset has a four-subset with negative product. Of the 81
tables exactly eight remain, listed in triple order \(012,013,023,123\).
\[
 0022,\quad 0033,\quad 1001,\quad 1122,\quad 1133,\quad 1331,\quad 2002,\quad 2332 .
\]
Each table consists of the medians in some linear order of the four
colors. There are 16 compatible linear orders, counting their reversals.

Choose a color \(A\) with a vertex uniquely maximizing a linear
functional on the configuration, and take it as the reference for the
cyclic labeling. No triple containing \(A\) can designate \(A\), by
the containing triangles computed above. For other colors \(B,C\),
place \(B\) before \(C\) when the designated color of \(\{A,B,C\}\)
is \(B\). For any three other colors, the four-color test gives a
median order on them and \(A\). In this local order \(A\) is an
endpoint. Reversing if needed puts \(A\) first, so the three comparisons
among the other colors are transitive. Thus they form one global order,
with \(A\) placed first. The restriction to any three colors has its
designated color as the median in that order. The finite check evaluates
the transitivity and median consequences directly on each of the eight
four-color rows.

\section{Nine colors and the integer example}

Number the colors \(0,\ldots,8\) in the round order starting at the
chosen reference color. Vertex \(i+9r\) belongs to color \(i\) in round
\(r\), for \(r=0,1,2\). Enumerate the \(8!=40\,320\) possible
linear orders beginning with \(0\). Keep those whose restrictions to
every four colors have one of the eight allowed median tables. There
are 128. Each row of \texttt{anc/nine-witnesses.txt} gives one such
order followed by seven vertex labels in counterclockwise order.

\newpage
For example, the first row gives the order \(0,1,\ldots,8\) and the
seven labels \(0,6,5,4,3,2,1\). For each row, take all 35 triples in their
listed order. Sort the labels in each triple. With at most two colors the
sorted sign is positive by Lemma~\ref{lem:rounds}. For a rainbow triple, restrict the
three rounds to its colors. The sorted sign is negative exactly when
the triple consists of a vertex of the median color and its two circular
neighbors in these restricted rounds. Multiply the sorted sign by the
sign of the sorting permutation to recover the orientation in the row.
All \(128\cdot35=4\,480\) signs are positive. In particular each consecutive directed edge of the
seven-word supports its other vertices. At each vertex the two
incident supporting edges expose it. Hence every remaining order gives
a convex heptagon, contradicting our assumption.

For sharpness take the following eight pairs of integer coordinates
in the displayed order.
\begin{gather*}
 (228531,0),\ (149372,80431),\ (162755,133163),\ (186667,179347),\\
 (172879,172879),\ (57232,171695),\ (29728,198951),\ (9141,219395).
\end{gather*}
These are the first round. The second and third rounds are their
images under \(R(x,y)=(-y,x-y)\) and \(R^2\), respectively. For
each of the 28 pairs of colors the 20 increasing triples in the
six-word are positive. All 2,024 triple determinants of the full
configuration are nonzero. For every one of the 346,104
seven-subsets, the integer calculation finds a four-subset with
negative determinant product. The even-parity test therefore excludes
a convex heptagon. This proves sharpness.

\section*{Verification}

The directory \texttt{anc/} includes the proof, witness table and
instructions for reproducing the computations. The geometry code in
\texttt{AlternatingTriangles.lean} uses definitions and lemmas from
Schroeder's Lean development~\cite{Schroeder}. The theorem
\texttt{TriangleThresholdAudit.planar\_sharp} in
\texttt{TriangleThresholdAudit.lean} allows arbitrary initial vertex
labels. It proves that the guarantee holds for families of \(n\)
triangles exactly when \(n\geq 9\).

The formalization uses Lean's \texttt{native\_decide} for nine checks in
the upper bound and four in the example. These checks rely on the Lean
compiler and native evaluator~\cite{Lean}. The independent script
\texttt{finite.py} repeats the finite calculations. For the integer
example it tests each seven-subset both by determinant signs and by
constructing its convex hull.

\end{document}